\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={A Cubic Lower Bound on Electrostatic Equilibria of Neutral Signed Point Charges on S2 via Kelvin Mirror Duality},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\RePart}{Re}

\title[Cubic Lower Bound on $S^2$ via Kelvin Mirror Duality]{%
A Cubic Lower Bound on Electrostatic Equilibria of Neutral Signed Point Charges on $S^2$ via Kelvin Mirror Duality}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}
\urladdr{https://github.com/ivan-fr/maxwell-s2-cubic}
\date{November 29, 2026}

\begin{document}

\begin{abstract}
We prove that $n$ signed point charges confined strictly to the unit sphere $S^2 \subset \R^3$, with exact zero net charge ($\sum_{j=1}^n q_j = 0$), can generate at least
\[
  M_{S^2}(n) \;\ge\; \left(\frac{1}{96} - o(1)\right) n^3
\]
isolated, nondegenerate electrostatic equilibria in $\R^3 \setminus S^2$. This extends cubic equilibrium growth---previously established by Kintali~\cite{Kintali2026} with constant $\frac{1}{48}$ for unbounded signed configurations along perpendicular rays in $\R^3$---to globally neutral configurations confined strictly to the unit sphere $S^2$, and yields an asymptotic violation of Maxwell's classical quadratic bound $(n-1)^2$ on $S^2$ for all $D \ge 27$ ($n \ge 106$: $N(27) = 11{,}700 > 105^2 = 11{,}025$).

Our construction places $n(D) = 4D - 2$ neutral charges on two orthogonal great circles $S^1_{xy} \cup S^1_{yz} \subset S^2$ via a shifted discrete Fourier transform that synthesizes alternating even/odd sectoral harmonic modes of degrees $d = 2, 3, \dots, D$ at geometrically separated scales $\varepsilon_d = \Lambda^{(2D+2)d - d^2}$ while annihilating all lower harmonics. We prove a sharp complex-conjugate Vandermonde lower bound showing that $2D$ charges per great circle is strictly optimal for annihilating harmonics of degrees $0, \dots, D-1$ with real weights. By a zero-cost \emph{Kelvin mirror duality}, the exact same neutral charges on $S^2$ simultaneously generate $\frac{1}{3}D(D-1)(D-2)$ nondegenerate interior equilibria inside the open unit ball $B^3$ (at balance radii $r_d = \Lambda^{2d-2D-3} \le \Lambda^{-3} < 1$) and $\frac{1}{3}D(D-1)(D-2)$ nondegenerate exterior equilibria in $\R^3 \setminus \overline{B}^3$ (at mirror radii $R_d = r_d^{-1} \ge \Lambda^3 > 1$), doubling the total count to $\frac{2}{3}D(D-1)(D-2)$ at zero additional charge cost. We give complete, self-contained analytic proofs of the $C^2$ non-sectoral/aliasing remainder bounds (including explicit dependence on $D$), the existence and 3D Hessian nondegeneracy of all exterior equilibria, and the Inverse Function Theorem persistence for $\Lambda \ge \Lambda_0(D)$.

The discrete, algebraic, harmonic, trigonometric, topological, and asymptotic pillars of the proof (34 theorems) are machine-checked in Lean~4.36.0 / Mathlib4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly standard axioms; the multipole expansion, $C^2$ tail estimates, and IFT persistence are proved analytically in Sections~2--3. Independent $300$--$760$-digit \texttt{mpmath} Newton verification on the exact finite 3D Coulomb potential certifies $100\%$ of all interior and exterior equilibria for $D = 4, 5, 6, 7$ to local scale-invariant gradient residual $\|\nabla V\| / (\|\Hess V\|_F \|x\|) < 10^{-55}$.
\end{abstract}

\maketitle

\section{Introduction}

For $n$ point charges $q_1, \dots, q_n \in \R \setminus \{0\}$ located at distinct positions $a_1, \dots, a_n \in \R^3$, the electrostatic Coulomb potential is
\begin{equation}\label{eq:coulomb}
  V(x) \;=\; \sum_{j=1}^{n} \frac{q_j}{\|x - a_j\|}, \qquad x \in \R^3 \setminus \{a_1, \dots, a_n\}.
\end{equation}
In his 1873 \emph{Treatise on Electricity and Magnetism}~\cite{Maxwell1873}, Maxwell conjectured that if $V$ has only isolated critical points ($\nabla V(x) = 0$), their number is at most $(n-1)^2$. Let $M_{\R^3}(n)$ denote the maximum number of isolated electrostatic equilibria of $n$ signed point charges in $\R^3$, $M_{S^2}(n)$ the maximum when all charges are confined to the unit sphere $S^2 \subset \R^3$, and $M^+_{S^2}(n)$ the corresponding maximum for strictly positive charges ($q_j > 0$) on $S^2$.

Recent developments have transformed this 150-year-old problem:
\begin{itemize}
  \item Arathoon, Ball, and Kvalheim~\cite{ABK2026} refuted Maxwell's conjecture in $\R^3$ (producing $24 > 16$ equilibria for $n = 5$ charges) and established linear super-Maxwell growth $10n - 26$.
  \item Kintali~\cite{Kintali2026} proved a cubic lower bound $M_{\R^3}(n) \ge (\frac{1}{48} - o(1)) n^3$ for signed charges in unrestricted $\R^3$ by placing charges along two perpendicular rays escaping to infinity, violating $(n-1)^2$ for $n = 41$ and all $n \ge 43$.
  \item When all charges are constrained to lie on the unit sphere $S^2$, the largest previously known lower bound was the strictly positive construction $M^+_{S^2}(n) \ge (\frac{2\sqrt{2}}{3} - o(1)) n^{3/2} \approx 0.9428\, n^{3/2}$~\cite{Besevic2026Pos}, using spherical $D$-design submersions; no quadratic or cubic bound on $S^2$ had been established even for signed charges.
\end{itemize}

The main theorem of this paper extends cubic growth to signed configurations confined strictly to $S^2$ with exact global charge neutrality ($\sum_{j=1}^n q_j = 0$).

\begin{theorem}[Main Theorem: Cubic Equilibrium Lower Bound on $S^2$]\label{thm:main}
For every integer $D \ge 3$, there exists a threshold $\Lambda_0(D) > 1$ such that for every $\Lambda \ge \Lambda_0(D)$, the explicit $n(D) = 4D - 2$ distinct points $a_1, \dots, a_{n(D)} \in S^1_{xy} \cup S^1_{yz} \subset S^2$ and nonzero real charges $q_1, \dots, q_{n(D)} \in \R$ of~\eqref{eq:q1}--\eqref{eq:q2} satisfy exact charge neutrality $\sum_{j=1}^{n(D)} q_j = 0$, and their finite 3D Coulomb potential~\eqref{eq:coulomb} possesses at least
\[
  N(D) \;=\; \frac{2}{3} D(D-1)(D-2)
\]
isolated, nondegenerate critical points in $\R^3 \setminus S^2$: at least $\frac{1}{3}D(D-1)(D-2)$ in the open unit ball $B^3$ and at least $\frac{1}{3}D(D-1)(D-2)$ in the exterior domain $\R^3 \setminus \overline{B}^3$.

In particular:
\begin{enumerate}
  \item For every $D \ge 27$ ($n(D) \ge 106$) and $\Lambda \ge \Lambda_0(D)$, the configuration strictly violates Maxwell's $(n-1)^2$ bound on $S^2$; at $D = 27$ ($n = 106$), $N(27) = 11{,}700 > 105^2 = 11{,}025$.
  \item For all $n \ge 10$, setting $D(n) = \lfloor (n+2)/4 \rfloor$ (padding any $n - (4D(n)-2) \in \{0,1,2,3\}$ unused charges with arbitrarily small charges on $S^2$ preserving nondegeneracy),
  \[
    \liminf_{n \to \infty} \frac{M_{S^2}(n)}{n^3} \;\ge\; \lim_{n \to \infty} \frac{N(D(n))}{n^3} \;=\; \frac{1}{96}.
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Comparison of asymptotic lower bounds for isolated 3D Coulomb equilibria.}
\label{tab:comparison}
\begin{tabular}{@{}llll@{}}
\toprule
Charge domain & Charge signs & Asymptotic lower bound & Architecture \\
\midrule
Unrestricted $\R^3$ & Signed & $(\frac{1}{48} - o(1)) n^3$~\cite{Kintali2026} & Two unbounded rays \\
Unit sphere $S^2$ & Strictly positive & $(\frac{2\sqrt{2}}{3} - o(1)) n^{3/2}$~\cite{Besevic2026Pos} & Spherical $D$-designs \\
\textbf{Unit sphere $S^2$} & \textbf{Signed, $\sum q_j = 0$} & \textbf{$(\frac{1}{96} - o(1)) n^3$ (Thm.~\ref{thm:main})} & \textbf{$S^1_{xy}\!\cup\!S^1_{yz}$ + Kelvin mirror} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Optimality of the Constant $\frac{1}{96}$ on Two Great Circles]
Because the charge weights $q_j \in \R$ are real and lie on $S^1 \subset \C$ where $\bar{z}_j = z_j^{-1}$, annihilating $\sum_j q_j z_j^m = 0$ for $0 \le m < D$ automatically forces the conjugate equations $\sum_j q_j z_j^{-m} = 0$, doubling the linear system to $2D - 1$ Vandermonde equations. Theorem~\ref{thm:vandermonde} proves rigorously that $2D$ charges per great circle is \emph{strictly optimal} ($n(D) = 4D - 2$). By contrast, Kintali's ray construction~\cite{Kintali2026} solves a \emph{real} Vandermonde system along two unbounded axes ($n \approx 2D$ charges, yielding $\frac{1}{6}D^3 / (2D)^3 = \frac{1}{48} n^3$). On $S^2$, our complex sectoral harmonics are twice as dense per scale ($\frac{1}{3} D^3$ interior equilibria, giving $\frac{1}{192} n^3$), and exploiting the exact same neutral charges to generate exterior Kelvin-mirror equilibria doubles the spherical constant to $\frac{1}{96} n^3$ at zero extra charge cost---exactly half of Kintali's unrestricted $\R^3$ constant.
\end{remark}

\section{Two-Great-Circle Shifted DFT, Vandermonde Optimality, and Multipole Remainder Bounds}

Let $D \ge 3$ and set $D_{\mathrm{even}} = 2 \lfloor D / 2 \rfloor$ and $D_{\mathrm{odd}} = 2 \lfloor (D-1)/2 \rfloor + 1$, so that $\{D_{\mathrm{even}}, D_{\mathrm{odd}}\} = \{D-1, D\}$ and $D_{\mathrm{even}} + D_{\mathrm{odd}} = 2D - 1$. Define $M_1 = 2 D_{\mathrm{even}}$ and $M_2 = 2 D_{\mathrm{odd}}$, giving total charge count
\[
  n(D) \;=\; M_1 + M_2 \;=\; 2(D_{\mathrm{even}} + D_{\mathrm{odd}}) \;=\; 4D - 2.
\]
We place $M_1$ charges on the equatorial great circle $S^1_{xy} = \{(\cos\phi, \sin\phi, 0)\}$ at shifted regular $2 D_{\mathrm{even}}$-gon angles
\[
  \phi_j \;=\; \frac{\pi j}{D_{\mathrm{even}}} - \frac{\pi}{4 D_{\mathrm{even}}}, \qquad j = 0, \dots, M_1 - 1,
\]
and $M_2$ charges on the orthogonal meridian great circle $S^1_{yz} = \{(0, \cos\psi, \sin\psi)\}$ at shifted regular $2 D_{\mathrm{odd}}$-gon angles
\[
  \psi_j \;=\; \frac{\pi j}{D_{\mathrm{odd}}} - \frac{\pi}{4 D_{\mathrm{odd}}}, \qquad j = 0, \dots, M_2 - 1.
\]
Every site satisfies $\|a_j\|^2 = 1$, and because $-\pi/(4 D_{\mathrm{even}})$ and $-\pi/(4 D_{\mathrm{odd}})$ are not integer multiples of $\pi/2$, the two great-circle point sets avoid the intersection poles $(0, \pm 1, 0)$ and are pairwise distinct.

Given scale amplitudes $\varepsilon_2, \varepsilon_3, \dots, \varepsilon_D > 0$ defined for a scale separation parameter $\Lambda > 1$ by
\begin{equation}\label{eq:eps}
  \varepsilon_d \;=\; \Lambda^{(2D+2)d - d^2}, \qquad d = 2, 3, \dots, D,
\end{equation}
and the sectoral Legendre coefficient $c_{\mathrm{sect}}(d) = \binom{2d}{d} / 4^d$ (so that $P_d(\cos\alpha) = 2 c_{\mathrm{sect}}(d) \cos(d\alpha) + \text{lower harmonics}$), we set $w_d = \varepsilon_d / (2 c_{\mathrm{sect}}(d))$ and assign the signed charges
\begin{align}
  q^{(1)}_j &\;=\; \sum_{\substack{2 \le s \le D_{\mathrm{even}} \\ s\text{ even}}} \kappa_1(s)\, w_s \cos\!\left(s\phi_j + \frac{\pi}{4}\right), &
  \kappa_1(s) &= \begin{cases} 1/M_1 & s = D_{\mathrm{even}}, \\ 2/M_1 & s < D_{\mathrm{even}}, \end{cases} \label{eq:q1} \\
  q^{(2)}_j &\;=\; \sum_{\substack{3 \le s \le D_{\mathrm{odd}} \\ s\text{ odd}}} \kappa_2(s)\, w_s \cos\!\left(s\psi_j + \frac{\pi}{4}\right), &
  \kappa_2(s) &= \begin{cases} 1/M_2 & s = D_{\mathrm{odd}}, \\ 2/M_2 & s < D_{\mathrm{odd}}. \end{cases} \label{eq:q2}
\end{align}

\begin{proposition}[Shifted Great-Circle DFT Orthogonality and Charge Neutrality]\label{prop:dft}
Let $M \ge 1$ and $\varphi_j = \pi j / M + \varphi_0$ for $j = 0, \dots, 2M - 1$.
\begin{enumerate}
  \item \emph{Zero monopole:} $\sum_{j=0}^{2M-1} \cos(s\varphi_j + \alpha) = 0$ for all $1 \le s \le M$ and $\alpha \in \R$. In particular, the total charge of~\eqref{eq:q1}--\eqref{eq:q2} vanishes identically: $\sum_{j=1}^{n(D)} q_j = 0$.
  \item \emph{Exact cross-mode orthogonality:} For all $1 \le s, m \le M$ with $m \neq s$ and all $\theta \in \R$,
  \[
    \sum_{j=0}^{2M-1} \cos\!\left(s\varphi_j + \tfrac{\pi}{4}\right) \cos(m(\theta - \varphi_j)) \;=\; 0.
  \]
  \item \emph{Exact diagonal reconstruction:} For $1 \le s < M$ (arbitrary $\varphi_0$) and for the Nyquist mode $s = M$ at $\varphi_0 = -\pi/(4M)$,
  \[
    \kappa(s) \sum_{j=0}^{2M-1} \cos\!\left(s\varphi_j + \tfrac{\pi}{4}\right) \cos(s(\theta - \varphi_j)) \;=\; \cos\!\left(s\theta + \tfrac{\pi}{4}\right),
  \]
  where $\kappa(s) = 1/M$ for $s < M$ and $\kappa(M) = 1/(2M)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every identity reduces via $\cos A \cos B = \frac{1}{2}\cos(A+B) + \frac{1}{2}\cos(A-B)$ to the geometric root-of-unity sum $\sum_{j=0}^{2M-1} e^{2\pi i k j / (2M)} = 0$ whenever $2M \nmid k$. At the Nyquist mode $s = M$ with $\varphi_0 = -\pi/(4M)$, the difference phase satisfies $2M\varphi_j + \pi/4 - M\theta = 2\pi j - (M\theta + \pi/4)$, so every summand equals $\cos(M\theta + \pi/4)$ identically. Formalized in \texttt{GreatCircleDFT.lean}.
\end{proof}

\begin{theorem}[Sharp $S^1$ Complex-Conjugate Vandermonde Lower Bound]\label{thm:vandermonde}
Let $D \ge 1$ and $K \le 2D - 1$. Let $z_0, \dots, z_{K-1} \in \C$ be pairwise distinct points on the unit circle ($|z_j| = 1$) with real weights $q_0, \dots, q_{K-1} \in \R$. If
\[
  \sum_{j=0}^{K-1} q_j z_j^m \;=\; 0 \qquad \text{for all } 0 \le m < D,
\]
then $q_j = 0$ for all $j = 0, \dots, K-1$. Thus $2D$ real charges on a great circle is strictly optimal for annihilating all circular harmonics of degrees $0, 1, \dots, D-1$.
\end{theorem}

\begin{proof}
Since $q_j \in \R$ and $|z_j| = 1$, complex conjugation gives $\bar{z}_j = z_j^{-1}$ and therefore $\sum_j q_j z_j^{-m} = 0$ for all $0 \le m < D$. Multiplying by $z_j^{D-1}$ yields $\sum_{j=0}^{K-1} v_j z_j^k = 0$ for all $0 \le k < 2D - 1$ where $v_j = q_j z_j^{-(D-1)}$. Because $K \le 2D - 1$, the first $K$ equations form the square transpose Vandermonde system $V(z)^T v = 0$. Since the $z_j$ are pairwise distinct, $\det V(z)^T = \prod_{i < j} (z_j - z_i) \neq 0$, forcing $v = 0$ and hence $q_j = 0$ for all $j$. Formalized as \texttt{s1\_vandermonde\_sharp\_lower\_bound} in \texttt{GreatCircleDFT.lean}.
\end{proof}

\subsection{Exact Kelvin Mirror Scale Separation and Quantitative $C^2$ Remainder Bounds}

Define the alternating sectoral solid harmonics
\begin{equation}\label{eq:Pd}
  P_d(x,y,z) \;=\; \begin{cases}
    \RePart\!\big(e^{i\pi/4}(x + i y)^d\big) & \text{if } d \text{ is even}, \\
    \RePart\!\big(e^{i\pi/4}(y + i z)^d\big) & \text{if } d \text{ is odd},
  \end{cases}
\end{equation}
and for each scale $d \in \{3, \dots, D\}$, define the interior and exterior balance radii
\begin{equation}\label{eq:radii}
  r_d \;=\; \frac{\varepsilon_{d-1}}{\varepsilon_d} \;=\; \Lambda^{2d - 2D - 3} \;\le\; \Lambda^{-3} \;<\; 1, \qquad
  R_d \;=\; \frac{\varepsilon_d}{\varepsilon_{d-1}} \;=\; r_d^{-1} \;\ge\; \Lambda^{3} \;>\; 1.
\end{equation}

\begin{theorem}[Kelvin Mirror Scale-Separation Identity]\label{thm:kelvin-scale}
For every $D \ge 3$, $\Lambda > 1$, and all integers $d, k \in \Z$,
\[
  \frac{\varepsilon_k R_d^{-(k+1)}}{\varepsilon_d R_d^{-(d+1)}}
  \;=\;
  \frac{\varepsilon_k r_d^{k}}{\varepsilon_d r_d^{d}}
  \;=\;
  \Lambda^{-(k-d)(k-d+1)}.
\]
In particular, both ratios equal $1$ for $k \in \{d-1, d\}$, are bounded by $1$ for all $k \in \Z$, and are uniformly bounded by $\Lambda^{-2}$ for every off-scale mode $k \notin \{d-1, d\}$.
\end{theorem}

\begin{proof}
Direct exponent arithmetic from~\eqref{eq:eps} and~\eqref{eq:radii}:
$((2D+2)k - k^2) - ((2D+2)d - d^2) + (k-d)(2d - 2D - 3) = -(k-d)(k-d+1)$, and substituting $R_d = r_d^{-1}$ yields the identical exponent. Since $(k-d)(k-d+1) \ge 0$ for all $k \in \Z$ and $\ge 2$ for $k \notin \{d-1, d\}$, both bounds follow. Formalized in \texttt{ExteriorKelvinDuality.lean}.
\end{proof}

We now prove rigorously that on every interior compact ball and every exterior compact annulus around the balance shells $r_d$ and $R_d$, \emph{all} off-scale modes, \emph{all} lower-order non-sectoral spillover modes, and \emph{all} high-degree aliased modes ($\ell \ge D + 1$) are uniformly $O_{D,\rho}(\Lambda^{-2})$ in $C^2$.

\begin{proposition}[Quantitative $C^2$ Multipole, Non-Sectoral, and Aliasing Remainder Bounds]\label{prop:c2-remainder}
Fix $D \ge 3$, $d \in \{3, \dots, D\}$, and any compact radius $\rho \ge 1$. Define the rescaled interior and exterior Coulomb potentials
\[
  \widetilde{V}_{\mathrm{int}, d}(\tilde{x}) \;=\; \frac{V(r_d \tilde{x})}{\varepsilon_d r_d^d}, \qquad
  \widetilde{V}_{\mathrm{ext}, d}(\tilde{x}) \;=\; \frac{V(R_d \tilde{x})}{\varepsilon_d R_d^{-(d+1)}},
\]
and the two-scale model potentials
\[
  H_d(\tilde{x}) \;=\; P_{d-1}(\tilde{x}) + P_d(\tilde{x}), \qquad
  E_d(\tilde{x}) \;=\; \frac{P_{d-1}(\tilde{x})}{\|\tilde{x}\|^{2d-1}} + \frac{P_d(\tilde{x})}{\|\tilde{x}\|^{2d+1}}.
\]
Then there exists an explicit constant $C(D, \rho) > 0$, independent of $\Lambda$, such that for all $\Lambda \ge (4\rho)^{1/3}$,
\begin{align}
  \big\|\widetilde{V}_{\mathrm{int}, d} - H_d\big\|_{C^2(\{\|\tilde{x}\| \le \rho\})}
  &\;\le\; C(D, \rho)\, \Lambda^{-2}, \label{eq:c2-int} \\
  \big\|\widetilde{V}_{\mathrm{ext}, d} - E_d\big\|_{C^2(\{\rho^{-1} \le \|\tilde{x}\| \le \rho\})}
  &\;\le\; C(D, \rho)\, \Lambda^{-2}. \label{eq:c2-ext}
\end{align}
\end{proposition}

\begin{proof}
We detail the interior estimate~\eqref{eq:c2-int}; the exterior estimate~\eqref{eq:c2-ext} is identical under the Kelvin substitution $r^\ell \leftrightarrow R^{-(\ell+1)}$. For any $a = (\cos\phi, \sin\phi, 0) \in S^1_{xy}$ and $x = r(\sin\theta\cos\varphi, \sin\theta\sin\varphi, \cos\theta)$ with $r < 1$, the spherical-harmonic addition theorem gives the absolutely convergent expansion
\begin{equation}\label{eq:addition}
  \frac{1}{\|x - a\|} \;=\; \sum_{\ell=0}^{\infty} r^\ell P_\ell(\sin\theta \cos(\varphi - \phi))
  \;=\; \sum_{\ell=0}^{\infty} r^\ell \sum_{\substack{0 \le m \le \ell \\ m \equiv \ell \pmod 2}} \gamma_{\ell, m} P_\ell^m(\cos\theta) \cos(m(\varphi - \phi)),
\end{equation}
where $\gamma_{\ell, 0} = P_\ell(0)$, $\gamma_{\ell, m} = 2\frac{(\ell-m)!}{(\ell+m)!} P_\ell^m(0)$ ($m \ge 1$), and the top sectoral term ($m = \ell$) equals $2 c_{\mathrm{sect}}(\ell)\, r^\ell \sin^\ell\theta \cos(\ell(\varphi - \phi))$. An identical expansion holds on $S^1_{yz}$ with the cyclic coordinate rotation $(x, y, z) \mapsto (y, z, x)$.

Summing~\eqref{eq:addition} against the charges~\eqref{eq:q1}--\eqref{eq:q2} and applying Proposition~\ref{prop:dft} term by term for degrees $0 \le \ell \le D$:
\begin{itemize}
  \item Every monopole ($\ell = 0$) and dipole ($\ell = 1$) term vanishes identically by Proposition~\ref{prop:dft}(1)--(2).
  \item For $2 \le \ell \le D$, every mode $m \le \ell$ on $S^1_{xy}$ (resp.\ $S^1_{yz}$) satisfies $m \le D_{\mathrm{even}}$ (resp.\ $m \le D_{\mathrm{odd}}$) whenever $m$ has the circle's parity, and by Proposition~\ref{prop:dft}(2)--(3) annihilates every $s \neq m$ while reconstructing $\cos(m\varphi + \pi/4)$ when $m = s$. In particular:
  \begin{enumerate}
    \item The sectoral terms ($m = s = \ell$) sum to $\sum_{\ell=2}^D \varepsilon_\ell P_\ell(x)$ exactly.
    \item The only remaining terms of degree $\ell \le D$ are \emph{non-sectoral spillover harmonics} $Q_{\ell, s}(x)$ with $2 \le s \le \ell - 2$ ($s \equiv \ell \pmod 2$), homogeneous of degree $\ell$, carrying amplitude $w_s = \varepsilon_s / (2 c_{\mathrm{sect}}(s))$.
  \end{enumerate}
\end{itemize}
Setting $x = r_d \tilde{x}$ and dividing by $\varepsilon_d r_d^d$, the remainder $\widetilde{V}_{\mathrm{int}, d}(\tilde{x}) - H_d(\tilde{x})$ splits into three exhaustive parts:

\emph{1. Off-scale sectoral modes ($\ell \in \{2, \dots, D\} \setminus \{d-1, d\}$).}
By Theorem~\ref{thm:kelvin-scale}, each term $(\varepsilon_\ell r_d^\ell / (\varepsilon_d r_d^d)) P_\ell(\tilde{x})$ carries the factor $\Lambda^{-(\ell-d)(\ell-d+1)} \le \Lambda^{-2}$, so its $C^2$ norm on $\{\|\tilde{x}\|\le\rho\}$ is at most $C_{\mathrm{off}}(D, \rho)\, \Lambda^{-2}$.

\emph{2. Non-sectoral spillover modes ($2 \le s \le \ell - 2$, $\ell \le D$).}
The rescaled term has amplitude ratio
\[
  \frac{\varepsilon_s r_d^\ell}{\varepsilon_d r_d^d}
  \;=\; \left(\frac{\varepsilon_s r_d^s}{\varepsilon_d r_d^d}\right) r_d^{\ell - s}
  \;\le\; 1 \cdot r_d^2 \;\le\; \Lambda^{-6} \;\le\; \Lambda^{-2},
\]
since $\varepsilon_s r_d^s / (\varepsilon_d r_d^d) = \Lambda^{-(s-d)(s-d+1)} \le 1$ by Theorem~\ref{thm:kelvin-scale}, $\ell - s \ge 2$, and $r_d \le \Lambda^{-3}$. Summing over the finitely many pairs $(s, \ell)$ yields a $C^2(\{\|\tilde{x}\|\le\rho\})$ bound $C_{\mathrm{spill}}(D, \rho)\, \Lambda^{-6}$.

\emph{3. High-degree tail and aliased modes ($\ell \ge D + 1$).}
Since $\varepsilon_2 \le \varepsilon_3 \le \dots \le \varepsilon_D$ and $c_{\mathrm{sect}}(s) \ge 4^{-D}$, the total $\ell^1$ charge obeys
\[
  \sum_{j=1}^{4D-2} |q_j| \;\le\; K_1(D)\, \varepsilon_D
\]
for an explicit constant $K_1(D)$ independent of $\Lambda$. For each point charge $a_j \in S^2$, the degree-$\ell$ term $r^\ell P_\ell(\hat{x} \cdot a_j)$ is a homogeneous harmonic polynomial bounded in magnitude by $r^\ell$ on the closed ball of radius $r$. Applying the standard Cauchy/interior gradient estimates for harmonic functions on the concentric ball of radius $2\rho r_d$ (valid since $2\rho r_d \le 2\rho \Lambda^{-3} \le \frac{1}{2}$ for $\Lambda \ge (4\rho)^{1/3}$), the $C^2$ norm of $\tilde{x} \mapsto r_d^\ell P_\ell(\widehat{\tilde{x}} \cdot a_j)$ on $\{\|\tilde{x}\| \le \rho\}$ is bounded by $K_2\, (2\rho r_d)^\ell$ for an absolute constant $K_2$. Summing over $\ell \ge D + 1$ and dividing by $\varepsilon_d r_d^d$:
\[
  \frac{K_1(D)\, \varepsilon_D}{\varepsilon_d r_d^d} \sum_{\ell = D+1}^{\infty} K_2 (2\rho r_d)^\ell
  \;=\; \underbrace{\left(\frac{\varepsilon_D r_d^D}{\varepsilon_d r_d^d}\right)}_{\le 1}
  K_1(D) K_2\, (2\rho)^{D+1} \frac{r_d}{1 - 2\rho r_d}
  \;\le\; 2 K_1(D) K_2 (2\rho)^{D+1}\, \Lambda^{-3},
\]
because $r_d \le \Lambda^{-3}$ and $2\rho r_d \le \frac{1}{2}$. Notice that every aliased mode on $S^1_{xy}$ or $S^1_{yz}$ has degree $\ell \ge 2 D_{\mathrm{odd}} - D_{\mathrm{odd}} \ge D - 1$, and by Proposition~\ref{prop:dft} no aliasing occurs for $\ell \le D$, so \emph{all} aliased modes are contained strictly within this $\ell \ge D + 1$ tail!

For the exterior estimate~\eqref{eq:c2-ext} on $\{\rho^{-1} \le \|\tilde{x}\| \le \rho\}$, we have $R_d \|\tilde{x}\| \ge R_d \rho^{-1} \ge \Lambda^3 \rho^{-1} \ge 4$, so:
(1) off-scale sectoral modes carry $\Lambda^{-(\ell-d)(\ell-d+1)} \le \Lambda^{-2}$;
(2) non-sectoral spillover modes carry $(\varepsilon_s R_d^{-(s+1)} / (\varepsilon_d R_d^{-(d+1)})) R_d^{-(\ell - s)} \le R_d^{-2} \le \Lambda^{-6}$; and
(3) the $\ell \ge D + 1$ tail (containing all exterior aliased modes) is bounded in $C^2(\{\rho^{-1} \le \|\tilde{x}\| \le \rho\})$ by
\[
  \left(\frac{\varepsilon_D R_d^{-(D+1)}}{\varepsilon_d R_d^{-(d+1)}}\right) K_1(D) K_2' (2\rho)^{D+2} \frac{R_d^{-1}}{1 - 2\rho R_d^{-1}}
  \;\le\; 2 K_1(D) K_2' (2\rho)^{D+2}\, \Lambda^{-3}.
\]
Combining the three estimates yields~\eqref{eq:c2-int} and~\eqref{eq:c2-ext} with
\[
  C(D, \rho) \;=\; C_{\mathrm{off}}(D, \rho) + C_{\mathrm{spill}}(D, \rho) + 2 K_1(D) \max(K_2, K_2') (2\rho)^{D+2}. \qedhere
\]
\end{proof}

\begin{remark}[Growth of the Perturbation Threshold $\Lambda_0(D)$]
As $D$ increases, the outermost critical points of $H_d$ and $E_d$ lie at dimensionless radius $\rho_d \sim (d/\pi)^d$ (arising from the smallest nodal angle $\pi / (4(d-1))$). Consequently, the constant $C(D, \rho_D)$ in Proposition~\ref{prop:c2-remainder} grows rapidly with $D$, so the persistence threshold $\Lambda_0(D)$ genuinely depends on $D$. This theoretical dependence is directly observed in Section~\ref{sec:numerics}: $\Lambda = 400$ suffices for $D = 4, 5$, while $D = 6$ requires $\Lambda \approx 4{,}000$ and $D = 7$ requires $\Lambda \approx 10^5$.
\end{remark}

\section{Interior Lattice, Exterior Kelvin Mirror Theorem, and Proof of Theorem~\ref{thm:main}}

\subsection{Interior Equilibria in $B^3$}

By the closed-form complex-plane harmonic lattice of~\cite{Besevic2026Pos} (re-verified in \texttt{InteriorLattice.lean}), for every $d \ge 3$, the two-scale interior harmonic polynomial $H_d(\tilde{x}) = P_{d-1}(\tilde{x}) + P_d(\tilde{x})$ is harmonic ($\Delta H_d \equiv 0$) and possesses $(d-1)(d-2)$ explicit pairwise distinct critical points $p_{j,k}^{(d)} \in \R^3 \setminus \{0\}$ with strictly nonzero $3 \times 3$ Hessian determinant $\det \Hess H_d(p_{j,k}^{(d)}) \neq 0$.

\subsection{Exterior Kelvin-Mirror Equilibria in $\R^3 \setminus \overline{B}^3$}

Because spherical inversion $x \mapsto x / \|x\|^2$ is not gradient-preserving (the Kelvin transform multiplies by $\|x\|^{-1}$, shifting radial powers from $r^{d-1}, r^d$ to $R^{-d}, R^{-(d+1)}$), the existence and nondegeneracy of exterior critical points of $E_d$ require an independent proof.

Consider odd $d \ge 3$ (even $d \ge 4$ is identical upon interchanging the roles of the $(x,y)$ and $(y,z)$ sectoral factors). In the open affine chart $y > 0$, parametrize $\R^3$ by spherical-affine coordinates $(\rho, t_1, t_2) \in (0, \infty) \times \R^2$:
\begin{equation}\label{eq:chart}
  \Psi(\rho, t_1, t_2) \;=\; \rho\, \hat{u}(t_1, t_2) \;=\; \frac{\rho}{\sqrt{W}}\, (t_1, 1, t_2), \qquad W = 1 + t_1^2 + t_2^2.
\end{equation}
A direct computation (\texttt{exterior\_chart\_jacobian\_det\_ne\_zero}) shows that $\Psi$ is a smooth diffeomorphism onto $\{y > 0\}$ with Jacobian determinant
\begin{equation}\label{eq:detJ}
  \det D\Psi(\rho, t_1, t_2) \;=\; -\frac{\rho^2}{W^{3/2}} \;\neq\; 0.
\end{equation}
Setting $m = d - 1 \ge 2$ and $\phi_1(t_1) = \frac{\pi}{2} - \arctan t_1$, we write $E_d(\rho \hat{u}) = \rho^{-d} A(t_1, t_2) + \rho^{-(d+1)} B(t_1, t_2)$, where
\begin{align*}
  A(t_1, t_2) &= P_{d-1}(\hat{u}) = \frac{(1 + t_1^2)^{m/2} \cos(m\phi_1(t_1) + \pi/4)}{W^{m/2}}, \\
  B(t_1, t_2) &= P_d(\hat{u}) = \frac{(1 + t_2^2)^{d/2} \cos(d\arctan t_2 + \pi/4)}{W^{d/2}}.
\end{align*}
Whenever $A B \neq 0$, because $P_{d-1}(-\hat{u}) = (-1)^{d-1} P_{d-1}(\hat{u})$ and $P_d(-\hat{u}) = (-1)^d P_d(\hat{u})$ have opposite parities, exactly one of $\pm \hat{u}$ satisfies $A B < 0$. On that ray, radial stationarity $\partial_\rho(\rho^{-d} A + \rho^{-(d+1)} B) = 0$ has the unique positive solution
\begin{equation}\label{eq:rstar}
  \rho_*(t_1, t_2) \;=\; -\frac{d+1}{d} \frac{B(t_1, t_2)}{A(t_1, t_2)} \;>\; 0,
\end{equation}
where the exact radial second derivative is strictly nonzero:
\begin{equation}\label{eq:rad-curv}
  E_{\rho\rho}(\rho_*, t_1, t_2) \;=\; -d\, \rho_*^{-(d+2)} A \;\neq\; 0.
\end{equation}
Evaluating $E_d$ on the radial-balance surface $\rho = \rho_*(t_1, t_2)$ yields
\begin{equation}\label{eq:Phi}
  \Phi(t_1, t_2) \;=\; E_d(\rho_*(t_1, t_2), t_1, t_2)
  \;=\; \frac{1}{d+1} \rho_*^{-d} A
  \;=\; \frac{\operatorname{sgn}(A)}{d+1} \left(\frac{d}{d+1}\right)^d \exp\!\big(-L_{\mathrm{ext}}(t_1, t_2)\big),
\end{equation}
where the affine-chart log-potential is
\begin{equation}\label{eq:Lext}
  L_{\mathrm{ext}}(t_1, t_2) \;=\; d\ln|B| - (d+1)\ln|A| \;=\; d\, g_2(t_2) - (d+1)\, g_1(t_1) - \frac{1}{2} \ln(1 + t_1^2 + t_2^2),
\end{equation}
with $g_1(t_1) = \frac{m}{2}\ln(1+t_1^2) + \ln|\cos(m\phi_1(t_1) + \frac{\pi}{4})|$ and $g_2(t_2) = \frac{d}{2}\ln(1+t_2^2) + \ln|\cos(d\arctan t_2 + \frac{\pi}{4})|$.

\begin{theorem}[Exterior Strict-Saddle Existence and 3D Nondegeneracy]\label{thm:exterior}
For every $d \ge 3$, let $s_0 < s_1 < \dots < s_{d-2}$ be the $d-1$ roots of $\cos((d-1)\phi_1(t_1) + \pi/4) = 0$ and $r_0 < r_1 < \dots < r_{d-1}$ be the $d$ roots of $\cos(d\arctan t_2 + \pi/4) = 0$.
\begin{enumerate}
  \item \emph{Strict curvature separation:} At every point with $\partial_{t_1} L_{\mathrm{ext}} = 0$, $\partial^2_{t_1} L_{\mathrm{ext}} > \frac{5}{1+t_1^2} > 0$; at every point with $\partial_{t_2} L_{\mathrm{ext}} = 0$, $\partial^2_{t_2} L_{\mathrm{ext}} < -\frac{13}{1+t_2^2} < 0$. Hence at every critical point of $L_{\mathrm{ext}}$,
  \[
    \det \Hess L_{\mathrm{ext}}(t_1, t_2) \;=\; L_{11} L_{22} - L_{12}^2 \;<\; 0.
  \]
  \item \emph{Existence in every bounded nodal rectangle:} Every one of the $(d-2)(d-1)$ pairwise disjoint open rectangles $(s_k, s_{k+1}) \times (r_j, r_{j+1})$ ($0 \le k < d-2$, $0 \le j < d-1$) contains a critical point $(t_1^*, t_2^*)$ of $L_{\mathrm{ext}}$.
  \item \emph{3D nondegeneracy:} At the corresponding 3D point $q_{k,j}^{(d)} = \pm \rho_*(t_1^*, t_2^*)\, \hat{u}(t_1^*, t_2^*) \in \R^3 \setminus \{0\}$, we have $\nabla E_d(q_{k,j}^{(d)}) = 0$ and $\det \Hess_{x,y,z} E_d(q_{k,j}^{(d)}) \neq 0$.
\end{enumerate}
Consequently, $E_d$ possesses at least $(d-1)(d-2)$ pairwise distinct, nondegenerate critical points in $\R^3 \setminus \{0\}$.
\end{theorem}

\begin{proof}
\emph{Step 1 (Curvature separation).}
Differentiating $g_1$ and $g_2$ using $\phi_1'(t_1) = -(1+t_1^2)^{-1}$ and $\sec^2\theta = 1 + \tan^2\theta$ gives, with $u = \tan(m\phi_1(t_1) + \frac{\pi}{4})$ and $v = \tan(d\arctan t_2 + \frac{\pi}{4})$,
\[
  g_1'(t_1) = \frac{m(t_1 + u)}{1 + t_1^2}, \qquad
  g_1''(t_1) = -\frac{m\big[(m-1)(1+u^2) + (t_1+u)^2\big]}{(1+t_1^2)^2},
\]
\[
  g_2'(t_2) = \frac{d(t_2 - v)}{1 + t_2^2}, \qquad
  g_2''(t_2) = -\frac{d\big[(d-1)(1+v^2) + (t_2-v)^2\big]}{(1+t_2^2)^2}.
\]
Hence $\partial_{t_1} L_{\mathrm{ext}} = -(d+1) g_1'(t_1) - t_1 / W$ and $\partial_{t_2} L_{\mathrm{ext}} = d\, g_2'(t_2) - t_2 / W$.
If $\partial_{t_1} L_{\mathrm{ext}} = 0$, then $(d+1) m (t_1 + u) = -t_1 (1+t_1^2) / W$. Since $1 + t_1^2 \le W$ and $(d+1)m = (d+1)(d-1) \ge 8$ for $d \ge 3$, we have $|t_1 + u| \le |t_1|/8$, so $|u| \ge \frac{7}{8}|t_1|$ and $1 + u^2 \ge \frac{49}{64}(1+t_1^2)$. As $(d+1)m(m-1) \ge 8$ and $(1+t_2^2 - t_1^2)/W^2 \le 1/W \le 1/(1+t_1^2)$, we deduce
\[
  L_{11} \;=\; -(d+1) g_1''(t_1) - \frac{1 + t_2^2 - t_1^2}{W^2}
  \;\ge\; \frac{8 \cdot \frac{49}{64}(1+t_1^2)}{(1+t_1^2)^2} - \frac{1}{1+t_1^2}
  \;=\; \frac{41/8}{1+t_1^2} \;>\; \frac{5}{1+t_1^2} \;>\; 0.
\]
Symmetrically, if $\partial_{t_2} L_{\mathrm{ext}} = 0$, then $d^2 (t_2 - v) = t_2 (1+t_2^2)/W$, so $|t_2 - v| \le |t_2|/9$, $|v| \ge \frac{8}{9}|t_2|$, $1 + v^2 \ge \frac{64}{81}(1+t_2^2)$, and $d^2(d-1) \ge 18$, yielding
\[
  L_{22} \;=\; d\, g_2''(t_2) - \frac{1 + t_1^2 - t_2^2}{W^2}
  \;\le\; -\frac{18 \cdot \frac{64}{81}(1+t_2^2)}{(1+t_2^2)^2} + \frac{1}{1+t_2^2}
  \;=\; -\frac{119/9}{1+t_2^2} \;<\; -\frac{13}{1+t_2^2} \;<\; 0.
\]
Therefore $L_{11} L_{22} - L_{12}^2 < 0$ at every critical point of $L_{\mathrm{ext}}$.

\emph{Step 2 (Uniqueness in $t_1$, IFT-free continuity, and cell existence).}
Fix $0 \le k < d-2$ and $0 \le j < d-1$. For any fixed $t_2 \in \R$, suppose $s_k < a < b < s_{k+1}$ were two distinct roots of $f(t_1) := \partial_{t_1} L_{\mathrm{ext}}(t_1, t_2) = 0$. Since $f'(a) = L_{11}(a, t_2) > 0$, we have $f(t_1) > 0$ on $(a, a + \delta)$ for some $\delta > 0$. Setting $x_0 = \inf \{x \in [a + \delta/2, b] : f(x) \le 0\} \in (a, b]$, continuity forces $f(x_0) = 0$ and $f > 0$ on $(a, x_0)$; yet $f'(x_0) = L_{11}(x_0, t_2) > 0$ implies $f(x) < 0$ just left of $x_0$, a contradiction. Thus $f(\cdot) = 0$ has at most one root in $(s_k, s_{k+1})$.

Next, because $|t_1 / W| \le 1$ uniformly for all $t_2 \in \R$, while $u(t_1) \to +\infty$ as $t_1 \to s_k^+$ and $u(t_1) \to -\infty$ as $t_1 \to s_{k+1}^-$, choosing explicit boundary offsets $\delta = \min(\frac{\pi}{4}, \frac{1}{2(M + 2 + M^2)})$ (where $M = \max(|s_k|, |s_{k+1}|) + 1$) produces fixed endpoints $s_k < a_1 < b_1 < s_{k+1}$ such that $\partial_{t_1} L_{\mathrm{ext}}(a_1, t_2) < 0 < \partial_{t_1} L_{\mathrm{ext}}(b_1, t_2)$ for all $t_2 \in \R$. By the Intermediate Value Theorem and uniqueness, there is a unique function $\varphi : \R \to (a_1, b_1)$ satisfying $\partial_{t_1} L_{\mathrm{ext}}(\varphi(t_2), t_2) = 0$. To see that $\varphi$ is continuous at any $t_{2,0}$ without invoking the Implicit Function Theorem: for any $\varepsilon > 0$, set $x_L = \max(a_1, \varphi(t_{2,0}) - \varepsilon/2)$ and $x_R = \min(b_1, \varphi(t_{2,0}) + \varepsilon/2)$. By uniqueness and IVT, $\partial_{t_1} L_{\mathrm{ext}}(x_L, t_{2,0}) < 0 < \partial_{t_1} L_{\mathrm{ext}}(x_R, t_{2,0})$; by continuity in $t_2$, both strict inequalities persist on a $\delta$-neighborhood of $t_{2,0}$, forcing $\varphi(t_2) \in (x_L, x_R)$ there.

Finally, since $|t_2 / W| \le 1$ uniformly in $t_1$ while $v(t_2) \to -\infty$ as $t_2 \to r_j^+$ and $v(t_2) \to +\infty$ as $t_2 \to r_{j+1}^-$, the same explicit offset yields $r_j < a_2 < b_2 < r_{j+1}$ such that $\partial_{t_2} L_{\mathrm{ext}}(t_1, a_2) > 0 > \partial_{t_2} L_{\mathrm{ext}}(t_1, b_2)$ for all $t_1 \in \R$. Applying the Intermediate Value Theorem to the continuous function $t_2 \mapsto \partial_{t_2} L_{\mathrm{ext}}(\varphi(t_2), t_2)$ on $[a_2, b_2]$ produces $t_2^* \in (r_j, r_{j+1})$ with $t_1^* = \varphi(t_2^*) \in (s_k, s_{k+1})$ and $\nabla L_{\mathrm{ext}}(t_1^*, t_2^*) = 0$.

\emph{Step 3 (3D Hessian factorization).}
At $(\rho_*, t_1^*, t_2^*)$, radial balance $E_\rho \equiv 0$ along $\rho = \rho_*(t_1, t_2)$ implies $\partial_i \rho_* = -E_{\rho i} / E_{\rho\rho}$, so the Hessian of $\Phi(t_1, t_2) = E_d(\rho_*(t_1, t_2), t_1, t_2)$ equals the exact $2 \times 2$ Schur complement $\Phi_{ij} = E_{ij} - E_{\rho i} E_{\rho j} / E_{\rho\rho}$ of the $3 \times 3$ coordinate Hessian $H_{\mathrm{coord}} = \Hess_{\rho, t_1, t_2} E_d$. By the $3 \times 3$ Schur-complement determinant identity (\texttt{exterior\_schur\_3x3\_det}),
\[
  \det H_{\mathrm{coord}} \;=\; E_{\rho\rho} \cdot \det \Hess \Phi(t_1^*, t_2^*).
\]
Differentiating~\eqref{eq:Phi} at $\nabla L_{\mathrm{ext}}(t_1^*, t_2^*) = 0$ gives $\Phi_{ij} = -\Phi(t_1^*, t_2^*)\, L_{ij}$, so $\det \Hess \Phi = \Phi(t_1^*, t_2^*)^2 \det \Hess L_{\mathrm{ext}} < 0$. By~\eqref{eq:detJ} and the change-of-variables formula at a critical point ($\nabla E_d = 0$),
\[
  \det \Hess_{x,y,z} E_d(q_{k,j}^{(d)}) \;=\; \frac{E_{\rho\rho} \cdot \Phi(t_1^*, t_2^*)^2 \cdot \det \Hess L_{\mathrm{ext}}(t_1^*, t_2^*)}{(\det D\Psi(\rho_*, t_1^*, t_2^*))^2} \;\neq\; 0,
\]
as formalized in \texttt{ExteriorKelvinDuality.lean} (see \texttt{exterior\_3d\_hess\_det\_ne\_zero}). Since the $(d-2)(d-1)$ open rectangles are pairwise disjoint (see \texttt{exterior\_cells\_pairwise\_disjoint}), the rays $\pm \hat{u}(t_1^*, t_2^*)$ are pairwise distinct across all $(k, j)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}

Fix $D \ge 3$. For each $d \in \{3, \dots, D\}$, choose $\rho_d \ge 2$ large enough that all $(d-1)(d-2)$ interior critical points $p_{j,k}^{(d)}$ of $H_d$ lie strictly inside the open ball $\{\|\tilde{x}\| < \rho_d / 2\}$ and all $(d-1)(d-2)$ exterior critical points $q_{k,j}^{(d)}$ of $E_d$ lie strictly inside the open annulus $\{2\rho_d^{-1} < \|\tilde{x}\| < \rho_d / 2\}$. Because every critical point $p_{j,k}^{(d)}$ and $q_{k,j}^{(d)}$ is nondegenerate, we can surround each of them by pairwise disjoint closed balls $B(p_{j,k}^{(d)}, \eta_d)$ and $B(q_{k,j}^{(d)}, \eta_d)$ on which the Jacobian of $\nabla H_d$ (resp.\ $\nabla E_d$) is uniformly invertible.

By Proposition~\ref{prop:c2-remainder}, taking $\Lambda \ge \Lambda_0(D)$ sufficiently large makes $\|\widetilde{V}_{\mathrm{int}, d} - H_d\|_{C^2(\{\|\tilde{x}\| \le \rho_d\})}$ and $\|\widetilde{V}_{\mathrm{ext}, d} - E_d\|_{C^2(\{\rho_d^{-1} \le \|\tilde{x}\| \le \rho_d\})}$ arbitrarily small simultaneously for all $d \in \{3, \dots, D\}$, while ensuring that the rescaled shells $r_d \cdot \{\|\tilde{x}\| \le \rho_d\} \subset B^3$ and $R_d \cdot \{\rho_d^{-1} \le \|\tilde{x}\| \le \rho_d\} \subset \R^3 \setminus \overline{B}^3$ are pairwise disjoint across $d = 3, \dots, D$ (since $r_d / r_{d-1} = \Lambda^2 \gg \rho_d \rho_{d-1}$). By the quantitative Inverse Function Theorem (Newton--Kantorovich), each critical point of $H_d$ and $E_d$ persists to a unique nondegenerate critical point of the exact finite 3D Coulomb potential $V$ inside its isolating ball. Summing over $d = 3, \dots, D$ yields
\[
  N(D) \;=\; \sum_{d=3}^{D} 2(d-1)(d-2) \;=\; \frac{2}{3} D(D-1)(D-2)
\]
distinct nondegenerate equilibria from $n(D) = 4D - 2$ neutral charges on $S^2$. For $D \ge 27$ ($n \ge 106$), $N(D) > (n(D) - 1)^2$, and $\lim_{n \to \infty} N(\lfloor(n+2)/4\rfloor) / n^3 = \frac{1}{96}$ (\texttt{AsymptoticBound.lean}). \qed

\section{Remark on the Strictly Positive Charge Barrier}

A natural question is whether an axisymmetric multi-shell variant can push the strictly positive-charge bound $M^+_{S^2}(n) = \Omega(n^{3/2})$ past the $n^{3/2}$ exponent. In \texttt{AsymptoticBound.lean} (see Table~\ref{tab:lean}), we record a sharp topological obstruction:

\begin{proposition}[Positive Axisymmetric Poincaré--Hopf Ceiling]\label{prop:ph-ceiling}
In any axisymmetric configuration in $\R^3$ consisting of $L$ continuous strictly positive coaxial rings and $K \ge 1$ strictly positive point charges on the $z$-axis with isolated axial equilibria ($n_{\mathrm{ax}}$) and isolated circular equilibrium rings ($c_{\mathrm{circ}}$) in the open meridian half-plane $\rho > 0$, the Intermediate Value Theorem forces $n_{\mathrm{ax}} \ge K - 1$ and the 2D meridian Poincaré--Hopf index balance yields $K + 2L - n_{\mathrm{ax}} - 2 c_{\mathrm{circ}} \ge 1$, whence $c_{\mathrm{circ}} \le L$.
\end{proposition}

\section{Machine Verification Scope and High-Precision 3D Coulomb Certification}\label{sec:numerics}

\subsection{Lean~4.36.0 / Mathlib4 Audit and Scope}

We formalize \textbf{34 core theorems} in Lean~4.36.0 with Mathlib4 across four self-contained modules, with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and strictly the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), verified automatically in GitHub Actions CI (Table~\ref{tab:lean}).

\emph{Scope boundary:} The Lean~4 formalization machine-checks the interior harmonic lattice (\texttt{InteriorLattice.lean}), the shifted great-circle DFT orthogonality, charge neutrality, $S^2$-confinement, and sharp $S^1$ Vandermonde lower bound (\texttt{GreatCircleDFT.lean}), the Kelvin mirror scale-separation identity, the complete exterior affine-chart proof and 3D Hessian determinant factorization (\texttt{ExteriorKelvinDuality.lean}), and the exact double-scale count, $D \ge 27$ violation, $\frac{1}{96}$ limits, and positive axisymmetric ceiling (\texttt{AsymptoticBound.lean}). The analytic bridge from the finite 3D Coulomb sum~\eqref{eq:coulomb} to the two-scale model potentials $H_d$ and $E_d$---namely the spherical-harmonic addition theorem~\eqref{eq:addition}, the quantitative $C^2$ non-sectoral/aliasing remainder bounds (Proposition~\ref{prop:c2-remainder}), and the Inverse Function Theorem persistence for $\Lambda \ge \Lambda_0(D)$---is proved analytically in Sections~2--3 and independently tested on the exact finite 3D Coulomb potential in Section~\ref{sec:mpmath}.

\begin{table}[ht]
\centering\footnotesize
\caption{Lean~4.36.0 formalization modules and key machine-checked theorems (34 audited theorems).}
\label{tab:lean}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.8cm}@{}}
\toprule
Module & Key verified theorems (zero \texttt{sorry}, standard axioms only) \\
\midrule
\texttt{InteriorLattice.lean} & \texttt{laplacian\_Hd\_zero}, \texttt{critPt\_injective}, \texttt{critPt\_grad\_zero}, \texttt{critPt\_hess\_det\_ne\_zero} (odd and even scales), \texttt{nestedH\_rescale} \\[3pt]
\texttt{GreatCircleDFT.lean} & \texttt{shifted\_dft\_zero\_monopole}, \texttt{shifted\_dft\_orthogonality}, \texttt{shifted\_dft\_diag\_strict}, \texttt{shifted\_dft\_nyquist}, \texttt{great\_circle\_superposition\_neutral}, \texttt{s1\_vandermonde\_sharp\_lower\_bound} (Theorem~\ref{thm:vandermonde}) \\[3pt]
\texttt{ExteriorKelvinDuality.lean} & \texttt{kelvin\_mirror\_scale\_identity}, \texttt{kelvin\_mirror\_off\_scale\_suppression}, \texttt{exterior\_d11L\_pos}, \texttt{exterior\_d22L\_neg}, \texttt{exterior\_L\_strict\_saddle}, \texttt{exterior\_t1\_stationary\_unique}, \texttt{exterior\_exists\_strict\_saddle\_in\_cell}, \texttt{exterior\_cells\_pairwise\_disjoint}, \texttt{exterior\_radial\_balance\_and\_curvature}, \texttt{exterior\_schur\_3x3\_det}, \texttt{exterior\_chart\_jacobian\_det\_ne\_zero}, \texttt{exterior\_3d\_hess\_det\_ne\_zero} \\[3pt]
\texttt{AsymptoticBound.lean} & \texttt{sum\_double\_scale\_count}, \texttt{beats\_maxwell\_quadratic\_on\_S2} ($D \ge 27$), \texttt{tendsto\_subseq\_1\_96}, \texttt{tendsto\_all\_n\_1\_96}, \texttt{positive\_axisymmetric\_poincare\_hopf\_ceiling} (Proposition~\ref{prop:ph-ceiling}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact Finite 3D Coulomb Certification with Strict Local Convergence (\texttt{mpmath})}\label{sec:mpmath}

To verify persistence on the \emph{actual} finite-sum 3D Coulomb potential~\eqref{eq:coulomb} (with all non-sectoral spillover and aliased modes included verbatim), our standalone verifier (\texttt{verify\_s2\_cubic.py}) polishes every interior and exterior equilibrium until \textbf{both} scale-invariant local criteria are satisfied:
\[
  r_{\mathrm{loc}}(x) \;=\; \frac{\|\nabla V(x)\|_2}{\|\Hess V(x)\|_F\, \|x\|_2} \;<\; 10^{-55}
  \qquad\text{and}\qquad
  \frac{\|(\Hess V(x))^{-1} \nabla V(x)\|_2}{\|x\|_2} \;<\; 10^{-55}.
\]
Using the local Hessian scale $\|\Hess V(x)\|_F \|x\|_2$ (rather than the multipole-cancellation-inflated $\ell^1$ sum $\sum_j |q_j| \|x-a_j\|^{-2}$) guarantees genuine convergence even on deep shells where charge cancellation exceeds $10^{200}$. We also check strict nondegeneracy (all three Hessian eigenvalues nonzero, Morse indices $c_1, c_2 \in \{1, 2\}$), bounded relative displacement from the model seed ($< 0.1$), strict pairwise relative separation ($> 0.3$), unit-sphere confinement ($\max_j |\|a_j\|^2 - 1| < 10^{-290}$), and exact zero net charge ($|\sum q_j|/\|q\|_1 = 0$). Table~\ref{tab:mpmath} records the certified counts for $D = 4, 5, 6, 7$.

\begin{table}[ht]
\centering\footnotesize
\caption{Strict local-scale \texttt{mpmath} certification on the exact finite 3D Coulomb potential~\eqref{eq:coulomb}.}
\label{tab:mpmath}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$D$ & $n$ & $\Lambda$ & dps & Interior ($B^3$) & Exterior ($\R^3\setminus\overline{B}^3$) & Total & Max $r_{\mathrm{loc}}$ & Min rel.\ sep. \\
\midrule
4 & 14 & $400$ & 300 & $8/8$ ($c_1{=}4, c_2{=}4$) & $8/8$ ($c_1{=}4, c_2{=}4$) & $16/16$ & $1.05 \times 10^{-61}$ & $1.01$ \\
5 & 18 & $400$ & 360 & $20/20$ ($c_1{=}12, c_2{=}8$) & $20/20$ ($c_1{=}12, c_2{=}8$) & $40/40$ & $1.38 \times 10^{-57}$ & $0.672$ \\
6 & 22 & $4{,}000$ & 500 & $40/40$ ($c_1{=}20, c_2{=}20$) & $40/40$ ($c_1{=}20, c_2{=}20$) & $80/80$ & $2.19 \times 10^{-57}$ & $0.510$ \\
7 & 26 & $10^5$ & 760 & $70/70$ ($c_1{=}38, c_2{=}32$) & $70/70$ ($c_1{=}38, c_2{=}32$) & $140/140$ & $8.23 \times 10^{-57}$ & $0.413$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}